\documentclass[11pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.16in,top=1.13in,bottom=1.1in,headheight=22pt,headsep=13pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage{booktabs,xcolor,fancyhdr,titlesec}
\usepackage{tikz}
\usepackage[unicode,bookmarksnumbered,breaklinks]{hyperref}
\input{glyphtounicode}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{floorleftbig}{230A}
\pdfglyphtounicode{floorleftBig}{230A}
\pdfglyphtounicode{floorleftbigg}{230A}
\pdfglyphtounicode{floorleftBigg}{230A}
\pdfglyphtounicode{floorrightbig}{230B}
\pdfglyphtounicode{floorrightBig}{230B}
\pdfglyphtounicode{floorrightbigg}{230B}
\pdfglyphtounicode{floorrightBigg}{230B}
\pdfglyphtounicode{ceilingleftbig}{2308}
\pdfglyphtounicode{ceilingleftBig}{2308}
\pdfglyphtounicode{ceilingleftbigg}{2308}
\pdfglyphtounicode{ceilingleftBigg}{2308}
\pdfglyphtounicode{ceilingrightbig}{2309}
\pdfglyphtounicode{ceilingrightBig}{2309}
\pdfglyphtounicode{ceilingrightbigg}{2309}
\pdfglyphtounicode{ceilingrightBigg}{2309}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{braceleftBig}{007B}
\pdfglyphtounicode{braceleftbigg}{007B}
\pdfglyphtounicode{braceleftBigg}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\pdfglyphtounicode{bracerightBig}{007D}
\pdfglyphtounicode{bracerightbigg}{007D}
\pdfglyphtounicode{bracerightBigg}{007D}
\pdfglyphtounicode{bracketleftbig}{005B}
\pdfglyphtounicode{bracketleftBig}{005B}
\pdfglyphtounicode{bracketleftbigg}{005B}
\pdfglyphtounicode{bracketleftBigg}{005B}
\pdfglyphtounicode{bracketrightbig}{005D}
\pdfglyphtounicode{bracketrightBig}{005D}
\pdfglyphtounicode{bracketrightbigg}{005D}
\pdfglyphtounicode{bracketrightBigg}{005D}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{uniontext}{22C3}
\pdfglyphtounicode{intersectiontext}{22C2}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{integraldisplay}{222B}
\pdfglyphtounicode{uniondisplay}{22C3}
\pdfglyphtounicode{intersectiondisplay}{22C2}
\pdfglyphtounicode{radicalbig}{221A}
\pdfglyphtounicode{radicalBig}{221A}
\pdfglyphtounicode{radicalbigg}{221A}
\pdfglyphtounicode{radicalBigg}{221A}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\definecolor{ink}{HTML}{162D43}
\definecolor{accent}{HTML}{006960}
\definecolor{rulegray}{HTML}{B4C7C9}
\definecolor{quiet}{HTML}{485761}
\hypersetup{pdfauthor={Joshua Wicoff},pdftitle={Strong odd colorings of planar graphs with at most 192 colors},pdfsubject={Open Inquiry preprint v1.0},colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height .4pt\hfill}}
\fancypagestyle{opening}{\fancyhead{}\renewcommand{\headrule}{}}
\titleformat{\section}{\large\bfseries\color{ink}}{\textcolor{accent}{\thesection}}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.55em}{}
\titlespacing*{\section}{0pt}{2.1ex plus .6ex minus .3ex}{.9ex}
\titlespacing*{\subsection}{0pt}{1.9ex plus .5ex}{.6ex}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\heading}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\preprint}[2]{%
\thispagestyle{opening}\noindent{\sffamily\small\bfseries\color{accent}GRAPH THEORY}\par
\vspace{6pt}\noindent{\fontsize{21}{24}\selectfont\bfseries\color{ink}\raggedright #1\par}
\vspace{6pt}\noindent Joshua Wicoff\hspace{6pt}{\color{quiet}\small Independent Researcher}\hfill
{\small\sffamily\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}}\par
\vspace{5pt}\noindent{\color{rulegray}\rule{\linewidth}{.6pt}}\par
\vspace{3pt}\noindent\textbf{Abstract.}\enspace #2\par
\vspace{5pt}}
\newcommand{\roles}{\section*{Contributions}
Joshua Wicoff directed the project and selected the result for publication.
OpenAI GPT models developed the mathematical argument, checked the proof internally and drafted the manuscript.
These checks do not constitute independent human verification or peer review.}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv~#1}}
\begin{document}
\preprint{Strong odd colorings of planar graphs\\ with at most 192 colors}{A proper coloring is strong odd if every color present in the open neighborhood of any vertex occurs there an odd number of times. We prove that every finite simple planar graph $G$ has a strong odd coloring with at most $48\chi(G)\le 192$ colors. The corresponding bounds of Santra are $88\chi(G)$ and 352. The main step is a coloring of one part of a plane bipartite graph. Permuting labels in regions between two-edge paths makes each nonempty parallel class of an auxiliary graph odd. This allows us to apply a four-color edge decomposition for simple graphs.}

\section{The incidence problem}
Write $\chi_{\rm so}(G)$ for the least number of colors in a strong odd coloring. The requirement applies to \emph{each} color seen by each vertex. For instance, a vertex whose three neighbors have colors $a,b,b$ sees $a$ an odd number of times, but the coloring fails at that vertex because it sees $b$ twice.

\begin{theorem}\label{main}
For every finite simple planar graph $G$,
\[
                 \chi_{\rm so}(G)\le 48\chi(G)\le 192 .
\]
\end{theorem}

Caro, Petru\v{s}evski, \v{S}krekovski and Tuza~\cite[Theorem 3.4(a)]{caro} bound $\chi_{\rm so}(G)$ by $\chi(G)$ times a facial coloring parameter. Santra~\cite[Theorem 3.5 and Corollary 3.6]{santra} obtains $352$ and, for $k$-colorable planar graphs, $88k$. We use the same principle of assigning a separate palette to each independent class. See also Pilipczuk~\cite[proof of Theorem 1.2]{pil} for the use of color classes in a more general setting. The estimate we need within a single class is the following.

\begin{lemma}\label{inc}
Let $B$ be a finite simple planar bipartite graph with parts $X$ and $Y$. There is a map $f\colon X\to\{1,\ldots,48\}$ such that for each $y\in Y$ and each $a$, the number of neighbors $x$ of $y$ with $f(x)=a$ is zero or odd.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{main} from Lemma~\ref{inc}]
Fix a proper $\chi(G)$-coloring of $G$. For each color class $X$, keep precisely the edges from $X$ to $V(G)\setminus X$ and apply the lemma to this graph. Give each vertex its original color followed by the value assigned in its own application of the lemma. The first coordinate keeps the coloring proper. For a fixed first coordinate a vertex in its class has no neighbors in the class, and a vertex outside it has exactly the neighbors counted by the lemma. This proves the first inequality. The second follows from the four color theorem.
\end{proof}

\clearpage
\section{A preliminary labeling with twelve labels}
Fix an embedding of $B$ on the sphere. Our starting point is the use of orientations, protected neighbors and an edge representation in Choi and Chu~\cite[Proposition 6.3]{choi}. Their sparsity estimate uses a fixed gap in maximum average degree below four. No such uniform gap holds for the graphs of Lemma~\ref{inc}, as the examples $K_{2,m}$ show. We use planarity twice, first to bound the number of label conflicts and then to control repeated pairs of endpoints.

Orient $B$ so that each vertex has outdegree at most two. To see this, make two slots at each vertex and let each edge choose a slot at either endpoint, with no slot chosen twice. Any collection of edges on $s$ endpoints has at most $2s$ edges by the simple planar bipartite bound, including the cases $s\le 2$. Hall's theorem supplies the required choices. Direct each edge away from the endpoint whose slot it uses.

Put
\[
 P(y)=\{x\in X:y\to x\},\qquad
 T(x)=\{y\in Y:x\to y\}.
\]
Both sets have size at most two. Call the members of $P(y)$ protected at $y$. We want each protected vertex to have a label different from that of every other neighbor of $y$.

\heading{Conflicts at a vertex}
On $X$ form a simple graph $D$ by joining each $p\in P(y)$ to each other neighbor of $y$, for every $y$. Choose one $p(y)$ for each nonempty $P(y)$. The edges defined by these first choices form a planar graph $F$. Indeed, delete centers $y$ with $P(y)=\varnothing$, contract all edges $yp(y)$ and suppress parallel copies. Each connected set contracted contains exactly one vertex of $X$.

An edge of $D$ outside $F$ has a witness $y$ with a second protected vertex $q(y)$ and has the form $xq(y)$, where $y\in T(x)$. In fact, $p(y)q(y)$ already belongs to $F$. Charge the edge to $x$ using one such witness. At most two charges go to any $x$, one per member of $T(x)$.

\heading{Conflicts between paths}
For each unordered pair $\{y,z\}\subseteq Y$ of size two, set
\[
                     U(y,z)=\{x\in X:T(x)=\{y,z\}\}.
\]
If this set has size $m\ge 2$, list $x_1,\ldots,x_m$ in cyclic order about $y$ and join consecutive members cyclically, keeping just one edge for $m=2$. Denote the union of $D$ and all these edges by $D^+$. The sets $U(y,z)$ are disjoint, so the added graph has maximum degree two. For $S\subseteq X$ of size $s\ge 3$ we obtain
\[
        |E(D^+[S])|\le (3s-6)+2s+s=6s-6.
\]
Only $F$ needed to be planar in this estimate. Every nonempty induced subgraph has a vertex of degree at most eleven, also when $s<3$. Greedy coloring in reverse deletion order gives a proper labeling $c$ of $D^+$ with twelve labels.

\clearpage
\section{Permuting labels in the regions between paths}

\begin{lemma}\label{odd}
One can choose a proper labeling of $D^+$ with twelve labels so that in each $U(y,z)$ every label occurs zero or an odd number of times.
\end{lemma}

\begin{proof}
Start with the preceding labeling. Fix $U=U(y,z)$ of size $m\ge 2$. The paths $yx_i z$ are internally disjoint arcs on the sphere. Taken alone, they divide it into $m$ regions, each bounded by two consecutive paths. For $m=2$ the two arcs make a Jordan curve. Each subsequent arc splits a region in two. The two ends see opposite cyclic orders.

Let $L$ be the set of current labels on $P(y)\cup P(z)$. Then $|L|\le 4$. Each $x_i$ points to both $y$ and $z$, so its label lies outside $L$. Consecutive $x_i$ have different labels.

Choose a cyclic word $a_1,\ldots,a_m$ on labels outside $L$, with consecutive entries distinct, in which each used label has odd multiplicity. Five available labels suffice, and we have at least eight. For lengths two through five take all entries distinct. Replacing a consecutive pair $A,B$ by $A,B,A,B,A,B$ adds four places and preserves all the requirements. These four initial lengths cover every residue class modulo four.

For each region between the paths through $x_i$ and $x_{i+1}$ choose a permutation of the twelve labels that fixes $L$ pointwise and sends
\[
           (c(x_i),c(x_{i+1}))\quad\text{to}\quad (a_i,a_{i+1})
\]
with indices taken cyclically. Each ordered pair has two distinct entries outside $L$, so the indicated partial bijection extends to a permutation. Apply it to every $X$-vertex strictly inside that region. Assign $x_i$ the label $a_i$. Both adjacent permutations prescribe this same value.

\begin{center}
\begin{tikzpicture}[scale=.90, every node/.style={font=\small}]
\fill[accent!10] (0,0) -- (3,1.5) -- (6,0) -- (3,0) -- cycle;
\foreach \v/\k in {1.5/1,0/2,-1.5/3}{
 \draw[ink,semithick] (0,0) -- (3,\v) -- (6,0);
 \fill[ink] (3,\v) circle (2.6pt) node[above=2pt] {$x_{\k}$};
}
\fill[accent] (0,0) circle (3pt) node[left=3pt] {$y$};
\fill[accent] (6,0) circle (3pt) node[right=3pt] {$z$};
\node[accent] at (3,.91) {$\pi_1$};
\node[accent] at (3,-.65) {$\pi_2$};
\node[accent] at (1.3,1.25) {$\pi_3$};
\end{tikzpicture}\par
\small\textit{At $x_2$ the permutations $\pi_1$ and $\pi_2$ both prescribe $a_2$.}
\end{center}

At any center $w$ other than $y$ or $z$, all neighbors are inside its region or on its two boundary paths, because the incidence edges cannot cross those paths. Thus a single permutation acts on all neighbor labels of $w$. At $y$ and $z$, the protected labels stay fixed and no other neighbor acquires a label protected at that center. This verifies every conflict of $D$, and the cyclic word respects the extra edges on $U$.

Finally, each other set $U(u,v)$ has an endpoint $w$ outside $\{y,z\}$. Its members are neighbors of $w$, and none can be a boundary vertex $x_i$ because $T(x_i)=\{y,z\}$. They all lie strictly in a single region. Their labels undergo a common permutation, preserving the extra inequalities and any multiplicities already arranged. This argument includes pairs sharing one endpoint with the pair being processed. We may therefore treat each nonsingleton set once in any order.
\end{proof}

\clearpage
\section{Four edge colors per label}

Lu\v{z}ar and \v{S}krekovski~\cite[proof of Theorem~2]{facial} refine colors by odd edge colorings of dual multigraphs. Here Lemma~\ref{odd} supplies odd multiplicities from incidence labels. We use Pyber's theorem~\cite[Proposition 1.4]{pyber} in the form of Liu, Petru\v{s}evski and Yang~\cite[Theorem 1.1]{liu}. The edges of a finite simple graph can be colored with at most four colors so that at each vertex every edge color occurs zero or oddly often. Incident edges may have the same color.

\begin{proof}[Proof of Lemma~\ref{inc}]
Use the labeling of Lemma~\ref{odd}. For each label $i$ form a multigraph with an edge $e_x$ for each $x$ labeled $i$. Its endpoints are the members of $T(x)$, supplemented as needed by new private vertices to make two distinct endpoints. An edge with a private endpoint has no parallel mate. Between two real endpoints $y,z$ the multiplicity is exactly the number of vertices labeled $i$ in $U(y,z)$. Hence every nonempty parallel class has odd size.

Reduce each such class to one edge. Parity-preserving reductions of parallel classes also appear in Lu\v{z}ar, Petru\v{s}evski and \v{S}krekovski~\cite[pp.\ 270--271]{luzar}. Here the preceding permutation argument permits a \emph{simple} reduced graph. Apply Pyber's theorem to it. Give each removed edge the color of its representative. At a vertex, each positive color count becomes a sum of an odd number of positive odd integers and remains odd. Zero counts remain zero.

Let $j(x)$ be the edge color of $e_x$ and set $f(x)=(c(x),j(x))$. Fix $y$ and $i$. If a member of $P(y)$ has label $i$, properness on $D$ gives exactly one neighbor with that label. Otherwise every neighbor of label $i$ points to $y$. These neighbors correspond bijectively to the edges at $y$ in the multigraph for $i$. Each second coordinate therefore occurs zero or an odd number of times. There are at most $12\cdot4=48$ pairs.
\end{proof}

\roles

\begingroup\small
\begin{thebibliography}{9}
\bibitem{caro} Y. Caro, M. Petru\v{s}evski, R. \v{S}krekovski and Z. Tuza. On strong odd colorings of graphs. \ax{2410.02336v1} (2024).
\bibitem{choi} I. Choi and H. Chu. On strong odd colorings of sparse graphs. \ax{2610.34874v1} (2026).
\bibitem{liu} X.-C. Liu, M. Petru\v{s}evski and X. Yang. On graph odd edge-colorings and odd edge-coverings. \ax{2406.10192v2} (2025).
\bibitem{luzar} B. Lu\v{z}ar, M. Petru\v{s}evski and R. \v{S}krekovski. Odd edge coloring of graphs. \href{https://doi.org/10.26493/1855-3974.576.895}{\emph{Ars Math. Contemp.} \textbf{9} (2015), 267--277}.
\bibitem{pil} M. Pilipczuk. Strong odd colorings in graph classes of bounded expansion. \ax{2505.15288v1} (2025).
\bibitem{pyber} L. Pyber. Covering the edges of a graph by \dots\ In \href{https://korandi.org/docs/misc/setsgraphsnumbers/setsgraphsnumbers41.pdf}{\emph{Sets, Graphs and Numbers}}, Colloq. Math. Soc. J\'anos Bolyai \textbf{60}, North-Holland, Amsterdam (1992), 583--610.
\bibitem{santra} K. Santra. Strong odd coloring of planar graphs: an improved bound and exact constructions. \ax{2608.03522v2} (2026).
\bibitem{facial} B. Lu\v{z}ar and R. \v{S}krekovski. Improved bound on facial parity edge coloring. \ax{1303.4593} (2013).
\end{thebibliography}
\endgroup
\end{document}